\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\kiwititle{Growth exponents for prime supports}{Growth exponents in the prime-support problem of Erd\H os and Straus}
\kiwiauthor
\date{January 3, 2027}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\exc}{\operatorname{exc}}
\newcommand{\archlink}[2]{\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/84eea0b5762164aa5a7fefc739f0cfbc9d16c3aa/#1}{#2}}

\begin{document}
\begin{abstract}
Given \(k>\pi(n)\), how many primes suffice to support more integers
than their own number in every \(k\)-element subset of \(\{1,\ldots,n\}\)?
We determine the growth exponent of the least such number when
\(k-\pi(n)=n^{\theta+o(1)}\) and \(k=o(n)\).
The exponent stays at \(1/2\) up to \(\theta=1/3\), then decreases
with slope \(-9/4\) until \(\theta=7/15\). Beyond that point it is the
upper envelope of the exponents obtained by taking products of a fixed
number of primes. The steeper segment comes from replacing each
quadruple of primes by a chain of integers. In the converse direction
we extract small subgraphs with more edges than vertices and control
the remaining prime factors by selecting two classes of labels.
\end{abstract}
\maketitle

\section{The exponents}\label{sec:exponents}

Write \(\supp(a)\) for the set of prime divisors of \(a\), with
\(\supp(1)=\varnothing\). A set \(P\) of primes supports the members of
\[
 A[P]=\{a\in A:\supp(a)\subseteq P\}.
\]
For \(\pi(n)<k\le n\), let \(f(k,n)\) be the least integer \(s\) such that
every \(k\)-element set \(A\subseteq [n]=\{1,\dots,n\}\) admits a set
\(P\) of exactly \(s\) primes with \(|A[P]|>s\). Here \(\pi(x)\) counts the
primes up to \(x\). Taking all primes up to \(n\) shows that \(f\) exists.
The order of the quantifiers matters. Finding a witness of size at most
\(s\) for each family leaves a problem if the sizes differ, since adjoining
a prime need not increase the number of supported integers.

Erd\H os~\cite[pp.~138 and 144]{Erdos} gave the asymptotics at
\(k=\pi(n)+1\), jointly with Straus, and at \(k\sim cn\) for fixed
\(0<c<1\). After (31) he suggested studying the intervening range
\(\pi(n)+1<k=o(n)\). This is the general part of Erd\H os problem
983~\cite{Problem}. The natural variable is the excess \(t=k-\pi(n)\).
Indeed, any number of primes included as individual integers can be
supported at a cost of one prime each. The difficulty lies in how the
additional integers share their prime divisors.

For \(0\le\theta\le1\) set
\[
 d_r(\theta)=\frac{1-1/r-\theta}{r-2}\quad(r=3,4,\dots),
 \qquad D(\theta)=\sup_{r\ge3}d_r(\theta).
\]
\begin{theorem}\label{thm:main}
Let \(\pi(n)<k=k(n)<n\) eventually and suppose that
\(t=k-\pi(n)=n^{\theta+o(1)}\), where \(0\le\theta\le1\). Then
\[
 f(k,n)=n^{B(\theta)+o(1)},\qquad
 B(\theta)=
 \begin{cases}
  1/2 & 0\le\theta\le 1/3,\\
  (5-9\theta)/4 & 1/3\le\theta\le 7/15,\\
  D(\theta) & 7/15\le\theta\le 1.
 \end{cases}
\]
\end{theorem}

For example, the next two segments of \(B\) are \(2/3-\theta\)
up to \(7/12\) and \(3/8-\theta/2\) from \(7/12\) to \(13/20\).
In general \(d_r\ge d_{r+1}\) exactly up to
\[
 \theta_r=1-\frac{2r-1}{r(r+1)}.
\]
These crossing points increase to \(1\), so successive comparison
gives the entire envelope, with \(D(1)=0\). Since the slopes of the
\(d_r\) are bounded in absolute value by one, \(D\) is continuous.
The chain exponent \((5-9\theta)/4\) meets \(d_3\) at \(7/15\),
where both equal \(1/5\). Thus \(B\) is continuous as well.

The theorem gives a polynomial estimate throughout the range of
Erd\H os's question. A general asymptotic equivalent for \(f\) remains
open. At \(\theta=1\), for instance, the assertion only gives \(n^{o(1)}\).

\subsection{Prior estimates}
The first part of Problem~983 asks whether
$2\pi(\sqrt n)-f(\pi(n)+1,n)$ tends to infinity, as conjectured by
Erd\H os and Straus~\cite[p.~140, (18)]{Erdos}.
Pomerance~\cite[p.~407]{Pom} disproved this in 1979. Combining the
corollary to his Theorem~2.2 with the lower bound of~\cite[p.~140]{Erdos},
he obtained $f(\pi(n)+1,n)=2\pi(\sqrt n)+1$ for arbitrarily large $n$.
He conjectured that the difference is nevertheless unbounded above.
In April 2026 Price shared a GPT-5.5 Pro answer~\cite{Price}
that obtains the same equality from Pomerance's inequality.
It uses products of adjacent vertices of a path on primes, together with the
two endpoint primes, in place of the Erd\H os--Straus cycle.
See Sothanaphan's exposition~\cite[post 6525]{Forum}.
Albayrak~\cite{Albayrak} reports computations for $n\le46$.

The bound $f(k,n)\le 2\pi(\sqrt n)+1$ follows from the estimate of
Erd\H os and Straus~\cite[p.~139, (14)]{Erdos} by monotonicity.
According to the \archlink{projects/prime-supports-and-deletion-thresholds/supporting/support/PRIORITY.md}{reading recorded on 12 December 2026}
in~\cite{Archive}, the note linked by Price~\cite[\S3, (9)]{Price} gives the lower bound
$\lfloor(\pi(\sqrt n)-1)/t\rfloor+1$ for $1\le t<\pi(\sqrt n)$.
Together these yield exponent $1/2$ for $t=n^{o(1)}$.
Paths of products of two primes occur in that note and in
Sothanaphan's discussion.

Woett~\cite[post 936]{Forum} claimed that $f(k,n)=(4+o(1))\sqrt n/\log n$
for $\pi(n)<k<(3/2+o(1))n/\log n$. The proposed modification of
the Erd\H os--Straus cycle has a small obstruction. For successive
edges $pq,qs$ on distinct odd primes the family contains
$pq,qs,2p,2q,2s$, five integers on four primes.
Theorem~\ref{thm:main} shows a drop in the exponent as soon as
\(\theta>1/3\).

A December search suggested that the repository~\cite{GC} treats small
excess and the cube-root transition. I could not consult the text,
so the extent of any overlap remains unresolved.

Write $s=\pi(\sqrt n)$ and $P=\pi(n^{1/3})$ in this paragraph.
AfwAllah~\cite[Theorem~1]{Afw} shows that $f(\pi(n)+t,n)\sim2s$
exactly when $t=o(P)$ and that $f(\pi(n)+t,n)=o(s)$ exactly when
$t/P\to\infty$. The note, dated 21 December 2026, also gives
two-sided bounds when $t/P$ tends to a positive constant. Its
upper estimate~\cite[\S5]{Afw} for $c_0P\le t\le2s$ with fixed $c_0>0$ is
\[
 f(\pi(n)+t,n)\le (1+o(1))(2s+t)\sqrt{P/(P+t)}.
\]
AfwAllah's Theorem~2 proves Pomerance's conjecture on unboundedness.

My
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/31502eb23d812eb377de83afa024d0364b12ca75/projects/prime-supports-and-deletion-thresholds/p16a-prime-supports.md}{repository note}
at revision \texttt{31502eb2}, pushed on 12 December 2026 at 21:51 UTC,
states the exponent formula
for $k=o(n)$ and outlines a proof. Here we determine
both branches above \(1/3\), including the matching upper bounds.

\subsection{Plan of proof}
For a family of labelled sets we call the number of labels minus the
size of their union its \emph{excess}. The sets may coincide.
For integers we take their prime supports as the sets. A positive
excess is a failure of Hall's condition. In Section~\ref{sec:lower}
we build families in which every small subfamily satisfies that
condition. Products of \(r\) primes give \(d_r\), while chains with
four primes at their ends give the steeper segment. In the upper
bound the same four primes reappear as the worst case in an
inequality for two sets of prime divisors.

Sections~\ref{sec:graphs} and~\ref{sec:thin} give the selection tools.
In Section~\ref{sec:upper} we find small subfamilies with room to spare
in their excess. Section~\ref{sec:exact} uses this margin to obtain one
size of witness for all families. We work first with
\(t=\lfloor n^\theta\rfloor\) and fixed \(\theta\) away from the endpoints.
All implicit constants may depend on the fixed exponents.

\section{Two constructions}\label{sec:lower}

\subsection{Choosing subsets of a pool}
We use the elementary counting bound underlying the small-set version
of Hall's condition for combinatorial batch codes. For the associated
extremal problem see~\cite{BB,BT}.

\begin{lemma}\label{lem:pool}
Fix \(r\ge3\) and \(N\ge r\) with \(N\le m\le\binom Nr\). There are \(m\) distinct
\(r\)-subsets of an \(N\)-element set such that no \(s\) elements
contain more than \(s\) of them for
\[
 1\le s\le c_r(N^{r-1}/m)^{1/(r-2)}.
\]
Here \(c_r>0\) depends only on \(r\).
\end{lemma}
\begin{proof}
Choose the \(m\) sets uniformly without replacement. For a fixed
\(s\)-set the probability that \(s+1\) specified draws all lie in it
is at most \((s/N)^{r(s+1)}\), since after each success the proportion
of available sets inside can only decrease. The union bound gives
\[
 \binom Ns\binom m{s+1}(s/N)^{r(s+1)}
 \le \left(\frac{e^2 m s^{r-2}}{N^{r-1}}\right)^{s+1}.
\]
Here we used \(\binom Ns\le(eN/s)^{s+1}\). Choose \(c_r<1\) to
make the base at most \(1/2\), and sum over \(s\ge1\) in the indicated
range. The probability of any violation is at most \(1/2\).
\end{proof}

For \(1/3<\theta<1\) take as pool the \(N=\pi(n^{1/r})\) primes up
to \(n^{1/r}\) and put \(m=N+t\). The prime number theorem gives
\(m\asymp n^\theta\) and \(\binom Nr=n^{1+o(1)}\). Use the \(m\)
products of the selected subsets and all primes up to \(n\) outside
the pool, giving exactly \(\pi(n)+t\) distinct integers. Each outside
prime contributes at most one supported integer. Thus a witness must
contain more pool primes than the bound in Lemma~\ref{lem:pool}, giving
\[
 \liminf_{n\to\infty}\frac{\log f(\pi(n)+t,n)}{\log n}
 \ge d_r(\theta)
\]
for each \(r\) with \(d_r(\theta)>0\). Taking the supremum gives
\(D(\theta)\).

\subsection{Replacing quadruples by chains}
Suppose \(1/3\le\theta<1/2\). Put \(P=Cn^\theta\log n\) with a large
constant \(C\), and take the pool of primes up to \((n/P)^{1/2}\).
Its size \(N\) and the number \(m=N+t\) satisfy
\[
 N\asymp (n/P)^{1/2}/\log n,\qquad m\sim n^\theta.
\]
In particular \(\binom N4\gg m\) for large \(n\), since
\(2(1-\theta)>\theta\). Choose \(m\) quadruples as in
Lemma~\ref{lem:pool}. For each quadruple \(\{a,b,c,d\}\) introduce
distinct primes \(u_0,\dots,u_{\ell+1}\), private to this quadruple.
Choose \(u_0,u_{\ell+1}\) in \((P/2,P]\) and the other \(\ell\) primes in
\((\sqrt n/2,\sqrt n]\), where
\[
 \ell=\left\lfloor c_0\frac{\sqrt n}{m\log n}\right\rfloor .
\]
The three prime ranges are disjoint for large \(n\). The prime
number theorem supplies \(2m\) end primes and \(m\ell\) interior primes
when \(C\) is large and \(c_0>0\) small. Use the integers
\begin{equation}\label{eq:chain}
 abu_0,\quad u_0u_1,\quad u_1u_2,\quad\dots,\quad
 u_\ell u_{\ell+1},\quad u_{\ell+1}cd .
\end{equation}
The two end products are at most \((n/P)P=n\), and all other products
are at most \(n\) as well. Each chain contributes one more integer
than it uses private primes. Including all primes up to \(n\) outside
the pool and the private sets therefore gives \(\pi(n)-N+m\) integers.

Given a witness, choose an inclusion-minimal subfamily of positive
excess among the supported integers. Every prime in its support
occurs at least twice, since deleting the unique integer using a prime
would preserve positive excess. This excludes every singleton prime.
Each private prime occurs in precisely two consecutive integers of
\eqref{eq:chain}, forcing the use of every chain in full or not at all.
If \(h\) chains use \(s\) pool primes, their excess is \(h-s\).
Thus \(h>s\), and the pool lemma forces \(s>c_4(N^3/m)^{1/2}\).
Counting the private primes alone gives
\[
 f(\pi(n)+t,n)\gg (N^3/m)^{1/2}\frac{\sqrt n}{m\log n}
 =n^{(5-9\theta)/4+o(1)} .
\]
The first factor has exponent \((3-5\theta)/4\), the second
\(1/2-\theta\). We will encounter these factors separately in the upper
bound.

At \(\theta=1/3\) this gives exponent \(1/2\). Since \(f(k,n)\) is
nonincreasing in \(k\) by restriction to a smaller family, this also
proves the lower bound for all smaller \(\theta\).

\section{Small subgraphs of positive excess}\label{sec:graphs}

Graphs may have loops and repeated edges. For an edge set \(F\) let
\(V(F)\) be its incident vertices and \(\exc(F)=|F|-|V(F)|\).
We call an inclusion-minimal edge set of positive excess a
\emph{bicycle}. It is connected, since excess adds over components,
and has excess exactly one, since deleting an edge decreases excess
by at most one. A spanning tree therefore leaves just two other
edges. In particular a bicycle contains at most two loops.

\begin{lemma}\label{lem:graph}
Suppose a graph on \(v\ge1\) vertices has at least \(v+2u\) edges,
where \(u\) is a positive integer. It contains bicycles
\(F_1,\dots,F_u\), each with \(O((1+v/u)\log(2v))\) edges, such that
for every \(I\subseteq\{1,\dots,u\}\)
\[
 \exc\biggl(\bigcup_{i\in I} F_i\biggr)\ge |I|.
\]
\end{lemma}

\begin{proof}
First, as long as \(v+u\) edges remain, we can find a short bicycle
by a ball growth argument related to the irregular Moore
bound~\cite{Moore}. Put \(\rho=1+u/v\) and choose an inclusion-minimal
nonempty edge set \(H\) with \(|H|\ge\rho|V(H)|\). For any
\(S\subseteq V(H)\) at least \(\rho|S|\) edges of \(H\) meet \(S\).
Indeed, for nonempty \(S\) the remaining edges number at most
\(\rho(|V(H)|-|S|)\) by minimality.

Let \(S_i\) be the ball of radius \(i\) in \(H\) about any vertex.
All edges meeting \(S_i\) lie inside \(S_{i+1}\). Unless that next
ball already contains more edges than vertices, it follows that
\(|S_{i+1}|\ge\rho|S_i|\). Thus a ball of radius at most
\[
 1+\lfloor\log v/\log\rho\rfloor\ll (1+v/u)\log(2v)
\]
has more edges than vertices. Take two edges outside a breadth-first
spanning tree of this ball. The tree paths from the centre to their
endpoints form a subtree, and adding the two edges gives positive
excess. Minimize within this union to find the required bicycle.

Choose such a bicycle \(F_i\), delete just one of its edges and
continue until we have \(u\) bicycles. To verify the assertion for \(I\),
add the chosen bicycles in reverse order. When adding \(F_i\) to the
current union \(G\), the intersection \(F_i\cap G\) is proper in
\(F_i\), since \(G\) lacks the deleted edge. Hence its excess is
nonpositive. As \(V(F_i\cap G)\subseteq V(F_i)\cap V(G)\),
\[
 \exc(F_i\cup G)\ge\exc(F_i)+\exc(G)-\exc(F_i\cap G)
 \ge 1+\exc(G).
\]
This proves the assertion even when many of the edges are shared.
\end{proof}

\section{Selecting prime supports}\label{sec:thin}

For a set of primes with product at most \(n^2\), list the primes
larger than \(n^b\) in decreasing order. Write \(a_i=\log_n p_i\) for
their exponents, padding the list with entries equal to \(b\) until
it has length at least two. Write \(r\) for this padded length.
The two largest positions will serve as graph vertices. We will
restrict the remaining positions to a small set of possible primes.

\begin{lemma}\label{lem:thin}
Fix \(0<b<\theta<1\) and \(\sigma>0\). Suppose there are
\(\gg n^\theta\) labelled sets as above, with repetitions allowed,
each satisfying
\begin{equation}\label{eq:thin}
 a_1\le\theta-\sigma,\qquad
 \frac{a_1+a_2}{2}+\sum_{i=3}^r(a_i-b)\le\theta-\sigma .
\end{equation}
For all sufficiently large \(n\), some \(O(n^b\log n)\) labels have
excess at least \(n^b\).
\end{lemma}

\begin{proof}
There are at most \(2/b\) primes above the cutoff in a label.
Separate the labels by the number of such primes, and divide
\((b,2]\) into intervals of fixed length at most \(\sigma b/10\).
Keep \(\gg n^\theta\) labels for which the intervals at each position
agree. Write \(A_i\) for the corresponding upper endpoints, using
\(A_i=b\) for a padded position, and put \(F=\sum_{i=3}^r(A_i-b)\).
By \eqref{eq:thin},
\[
 A_1\le\theta-\sigma/2,\qquad
 \theta-F\ge (A_1+A_2)/2+\sigma/2 .
\]

At position \(i\ge3\) divide the possible primes into groups of
size at most \(\lceil n^b\rceil\). This takes \(O(n^{A_i-b})\) groups.
Give each label the colour consisting of the ordered list of its
groups. There are \(M\ll n^F\) colours, with one colour for the empty
list. For any two colours, all primes used by those colours outside
the first two positions, together with all primes up to \(n^b\),
form a set of size \(O(n^b)\).

We claim that two colours, possibly equal, suffice to form
\(\gg n^{A_2+\sigma/2}\) disjoint pairs of labels agreeing at the first
position. Use a fixed dummy vertex for each missing position.
Choose the two colours independently and uniformly from the \(M\)
colours. At a first vertex with \(d\ge4\) labels the expected number
of disjoint pairs available is
\begin{equation}\label{eq:pairs}
 \gg (d/M)\min\{1,d/M\}.
\end{equation}
Indeed, if at least half the labels belong to colours occurring twice
or more there, pair them within each such colour, leaving at most
one per colour. This gives at least \(d/6\) pairs before selection,
each retained with probability at least \(1/M\). Otherwise more than
\(d/2\) colours occur once. The chance of drawing two distinct such
colours is \(\gg d^2/M^2\), and then one pair is available.

There are \(O(n^{A_1})\) first vertices. At least half the labels lie
at vertices with \(d\ge c n^{\theta-A_1}\) for a suitably small constant
\(c>0\), so their degrees tend uniformly to infinity. Summing
\eqref{eq:pairs} gives an expected pair count
\[
 \gg n^{\theta-F}\min\{1,n^{\theta-F-A_1}\}
 \ge n^{A_2+\sigma/2},
\]
where the last inequality uses \(A_1\ge A_2\) and the two bounds
above. Fix colours achieving at least this order of magnitude.

Turn each pair into an edge between its two second vertices. This
graph has \(O(n^{A_2})\) vertices. Write \(R\) for the set of primes
covered by the two colours outside the first two positions, including
all primes up to \(n^b\). Put \(u=|R|+\lceil n^b\rceil\).
If \(v\) is the vertex count, the graph has at least \(v+2\max\{u,v\}\)
edges for large \(n\), since \(A_2\ge b\). Apply Lemma~\ref{lem:graph}
with parameter \(\max\{u,v\}\) to ensure a cost of \(O(\log n)\) edges
per bicycle. Keep just \(u\) bicycles. Their union has \(h=O(n^b\log n)\) edges
on at most \(h-u\) vertices. Lifting the edges gives \(2h\) labels
using at most \((h-u)+h+|R|\) primes, since each pair uses one
common first vertex at most. Even two labels with identical supports
remain distinct when paired. The excess is therefore at least
\(u-|R|\ge n^b\).
\end{proof}

\begin{corollary}\label{cor:direct}
Let \(1/3<\theta<1\), \(D(\theta)<b<\theta\) and \(\eta>0\).
Suppose \(\gg n^\theta\) labelled sets have product at most \(n\)
and use only primes at most \(n^{\theta-\eta}\).
Some \(O(n^b\log n)\) labels have excess at least \(n^b\).
\end{corollary}
\begin{proof}
If \(r=2\), both padded exponents are at most
\(\max\{\theta-\eta,b\}<\theta\). If \(r\ge3\), the average of the
largest two exponents is at least the overall average. Thus the
second expression in \eqref{eq:thin} is at most
\[
 (1-1/r)\sum_{i=1}^r a_i-(r-2)b
 \le 1-1/r-(r-2)b\le\theta-(b-D(\theta)).
\]
The two inequalities of Lemma~\ref{lem:thin} follow with fixed slack.
\end{proof}

\section{Finding a small family with excess}\label{sec:upper}

Fix \(1/3<\theta<1\), \(\theta\ne1/2\), and let \(A\subseteq[n]\)
have size \(\pi(n)+\lfloor n^\theta\rfloor\). For all sufficiently small
fixed \(\epsilon>0\) we will find a subfamily \(E\subseteq A\) satisfying
\begin{equation}\label{eq:goal}
 |E|\ll n^{B(\theta)+\epsilon}\log^2 n,\qquad
 |E|-\left|\bigcup_{a\in E}\supp(a)\right|\ge 2n^\delta
\end{equation}
for some fixed \(\delta>0\).

\subsection{Pairing above the square root}
An integer in \([n]\) has at most one prime divisor above \(\sqrt n\).
For a family of \(m\) integers using \(h\) such primes, keep all
integers with no such divisor as individual labels. At each prime
above \(\sqrt n\), form disjoint pairs of the integers divisible by it,
discarding at most one integer. Use each pair as one label, removing
the common large prime from the union of its supports.
This gives at least \((m-h)/2\) labels. Each support has product
at most \(n\), since both cofactors in a pair are at most \(\sqrt n\).
Returning from any collection of labels to the integers preserves at
least the same excess, since a pair adds one integer and at most
one prime.

For \(\theta>1/2\), \(m=|A|\) and \(h\le\pi(n)\) give
\(\gg n^\theta\) labels with all primes at most \(\sqrt n\).
Take \(b=D(\theta)+\epsilon<\theta\) and use
Corollary~\ref{cor:direct} with \(\eta=\theta-1/2\).
Expanding the selected labels into integers gives \eqref{eq:goal}
for any sufficiently small \(\delta<b\).

\subsection{The range between the cube and square roots}
Suppose \(1/3<\theta<1/2\). Choose \(0<\eta<\epsilon/10\) so small
that \(\theta-\eta>1/3\), and call a prime large if it exceeds
\(n^{\theta-\eta}\). Each integer has at most two distinct large
prime divisors. If at least \(t/2\) integers have none, use
Corollary~\ref{cor:direct} with \(b=D(\theta)+\epsilon<\theta\).
Since \(D(\theta)\le B(\theta)\), this gives \eqref{eq:goal}.

Otherwise form a graph on the large primes. Each integer with two
large divisors gives an edge between them. An integer with exactly one
gives a loop there. The number of edges exceeds the number of vertices
by at least \(t/2\). Let \(u=\lfloor t/4\rfloor\). Choose an
inclusion-minimal edge set of excess at least \(2u\). Its excess is
exactly \(2u\) and each vertex occurs in at least two distinct edges,
since we could otherwise remove its only edge. If \(v\) vertices occur,
at most \((v+2u)/2\) of them exceed \(\sqrt n\), as each edge uses
at most one such prime. Therefore
\[
 v\le\pi(\sqrt n)+(v+2u)/2,\qquad v\ll\sqrt n .
\]
Apply Lemma~\ref{lem:graph} to obtain \(u\) bicycles of size
\(O(n^{1/2-\theta}\log n)\). Any \(j\) of them together use at least
\(j\) more integers than large primes.

It remains to count their smaller prime divisors. On ordinary edges
these are all at most \(n^q\), where \(q=1-2\theta+2\eta\), because
the integer has two large factors. We may include every prime up to
\(n^q\) once for the whole family. Each bicycle has at most two loops.
For each loop remove the large prime from its support. The remaining
primes have product at most \(n^H\), where \(H=1-\theta+\eta\).
Give each bicycle a label consisting of the union of its remaining
loop supports, possibly empty.

We apply Lemma~\ref{lem:thin} to these labels with
\[
 b=\frac{3-5\theta}{4}+\epsilon .
\]
Indeed \(q<b<\theta\) for sufficiently small \(\epsilon\), since
\((3-5\theta)/4-(1-2\theta)=(3\theta-1)/4>0\).
The product of each support is at most \(n^{2H}\), and all its
exponents are at most \(\theta-\eta\) before padding.
For \(r=2\) this suffices. For \(r\ge4\), averaging as in
Corollary~\ref{cor:direct} bounds the second expression in
\eqref{eq:thin} by
\[
 2H(1-1/r)-(r-2)b .
\]
At \(r=4\) this equals \(\theta+3\eta/2-2\epsilon\).
It decreases thereafter, since the increment is
\(2H/(r(r+1))-b<0\).

For \(r=3\) the total product bound alone would lose information.
Assign each of the three primes to a loop whose support contains
it. Two belong to the same loop, so \(a_2+a_3\le H\), whence
\(a_3\le H/2\). Thus
\[
 \frac{a_1+a_2}{2}+a_3-b
 \le \frac{\theta-\eta}{2}+\frac{3H}{4}-b
 =\theta+\eta/4-\epsilon .
\]
This verifies both conditions with a fixed positive margin.

The lemma selects \(j=O(n^b\log n)\) bicycles whose loop supports use
at most \(j-n^b\) smaller primes. Let \(E\) be the integers in the
union of their edges, counting each integer once. By the excess
property in Lemma~\ref{lem:graph}, after including the smaller
prime divisors the excess is at least \(j-(j-n^b)-n^q\).
This is at least \(2n^\delta\) for any sufficiently small \(\delta<b\).
Furthermore
\[
 |E|\ll n^{b+1/2-\theta}\log^2 n
 =n^{(5-9\theta)/4+\epsilon}\log^2 n .
\]
This proves \eqref{eq:goal} in the remaining range.

\section{One prescribed size of support}\label{sec:exact}

First recall the estimate of Erd\H os and Straus~\cite[(14)]{Erdos} \(f(k,n)\le 2\pi(\sqrt n)+1\)
for \(k>\pi(n)\) and large \(n\). Write \(s=\pi(\sqrt n)\).
Take the first \(s\) primes and \(s+1\) further primes up to \(n\),
giving priority to those dividing at least two members of \(A\).
If all \(s+1\) are of this kind we support at least \(2s+2\)
integers. Otherwise every omitted prime costs at most one integer,
leaving at least \(k-(\pi(n)-2s-1)\ge2s+2\). This supplies the upper
bound for \(\theta\le1/3\).

For \(1/3<\theta<1\), \(\theta\ne1/2\), choose \(\epsilon\) as in
Section~\ref{sec:upper} with \(B(\theta)+2\epsilon<1/2\) and set
\[
 s=\left\lceil n^{B(\theta)+2\epsilon}\right\rceil .
\]
Take \(E\) as in \eqref{eq:goal}, decreasing \(\delta\) if necessary
so that \(\delta<B(\theta)\). Its prime support together with all
primes up to \(n^\delta\) has size \(o(s)\) and still supports more
integers than its size.

If at least \(s\) distinct primes above \(n^{1-\delta}\) occur in
\(A\), enlarge this support to size \(s\) using those primes. Each
new prime adds a newly supported integer because its cofactor is at
most \(n^\delta\).

Otherwise the total number of primes above \(\sqrt n\) occurring in
\(A\) is at most \(n^{1-\delta}+s=o(n/\log n)\). We now start afresh.
Even after discarding up to \(s\) integers we have \(\gg n/\log n\)
labels from the pairing at \(\sqrt n\), by the prime number theorem.
Fix \(0<b'<B(\theta)/3\) and choose \(1/2<\theta'<1\) sufficiently
close to one that \(D(\theta')<b'\). The pairing argument and
Corollary~\ref{cor:direct} with these parameters give a block of at
most \(M=C n^{b'}\log n\) integers of excess at least \(n^{b'}\),
with \(C\) independent of the discarded integers.

Remove the block and repeat until the number of selected integers
first exceeds \(s\). The disjoint blocks number at least \(s/M\).
Their excesses add as lower bounds, so their union uses at most
\[
 s+M-(s/M)n^{b'}\le s
\]
primes for large \(n\), since \(M=o(s/\log n)\). Any additional
primes now suffice to reach size \(s\). This proves the common-size
bound for every sufficiently small \(\epsilon>0\).

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Combining the bounds and letting \(\epsilon\) tend to zero proves
the formula for fixed powers \(t=\lfloor n^\theta\rfloor\) with
\(0<\theta<1\), \(\theta\ne1/2\). For \(t=n^{\theta+o(1)}\) and
\(0<\theta<1\), compare with fixed powers on both sides of \(\theta\).
Monotonicity in \(k\) and continuity of \(B\) give the result, including
at \(1/2\). At zero use the classical upper bound and compare from
above in \(t\). At one compare from below in \(t\) and use \(f\ge1\),
since \(k<n\) permits a family omitting 1.
\end{proof}

\section*{Declarations}
\declaration{Formal verification and availability}
The Lean 4 formalization of Theorem~\ref{thm:main} is the declaration
\archlink{formalization/KiwiLean/P16a.lean}{\texttt{KiwiLean.P16a.exponent}},
with \texttt{prime\_support\_exponent} giving the case \(k=o(n)\).
The \archlink{formalization/KiwiLean/P16a/Support.lean}{definition}
fixes the exact size before quantifying over families. The
\archlink{formalization/replays/check-p16a.sh}{replay script}
in~\cite{Archive} checks 226 local modules, including proofs of
additional estimates beyond the scope of this paper. It audits
the endpoint declarations for axioms other than propositional
extensionality, choice and quotient soundness. The present proof
follows the formalization in using ball growth, loops and two
colours. In the colour selection step Lean counts intersections by
Cauchy--Schwarz, while here we average over two random colours.

\kiwideclarations{Archive}{Theorem~\ref{thm:main}}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}